\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,microtype,xcolor,hyperref}
\definecolor{ink}{RGB}{22,71,93}
\hypersetup{colorlinks=true,citecolor=ink,urlcolor=ink,linkcolor=ink,
pdfauthor={Ruiqing Yan, Ting Gan},
pdftitle={Sublinear Stable Compression for Unions of Chains and Boolean Threshold Models}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Hc}{\mathcal H}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\begin{document}
\title{Sublinear Stable Compression for Unions of Chains\\and Boolean Threshold Models}
\author{Ruiqing Yan \qquad Ting Gan\\[4pt]\normalsize School of Computer Science, Wuhan University}
\date{}
\maketitle

\begin{abstract}

A threshold on a single coordinate can be learned stably from one
example. On a grid with $M$ coordinates, a stable learner that must
return a coordinate threshold needs $\Theta(M)$ examples in the worst
case for every side length at least two. We show that allowing the learner
to predict outside the class reduces this cost to $O(M^{5/7})$ uniformly
in the side length, answering the first question in Section 6 of Wu (2026).
Our deterministic scheme works for any union of $M$ inclusion chains,
sends no auxiliary information, and preserves the retained set under
deletion of discarded examples. It also retains at most $O(\sqrt{Mr})$
examples when the labels form at most $r$ runs in each order.
On sufficiently large grids the optimal cost is constant for at most
two runs and $\Theta(\sqrt M)$ for every fixed run bound of at least
three. The key step is to round a fractional predictor one cut at a time.
A small subset of examples certifies each choice. We extend this method
to unions of fixed-size Boolean combinations of thresholds, with a
polylogarithmic loss in the bound.
\end{abstract}

\section{Introduction}

Suppose a labeled sample can be separated by a threshold on one of
$M$ coordinates. If we know the coordinate, it suffices to keep a
negative example with the largest value there and predict one strictly
above it. If there are no negatives, we predict one everywhere.
Deleting any of the discarded examples leaves this rule unchanged.

What if we have to choose the coordinate too? A natural strategy is to
take the first coordinate that separates the sample. Deleting a single
example can make an earlier coordinate separate the remaining points.
To keep the choice stable, we may have to remember why each earlier
coordinate failed. Can we avoid this cost by allowing the learner to
return a predictor outside the class?

\paragraph{The grid problem.}
For integers $M,N\ge1$, let $X=\{0,\ldots,N-1\}^M$ and consider
\[
\Hc_{M,N}=\{x\mapsto\ind[x_j\ge a]\mid
  1\le j\le M,\ 0\le a\le N,\ a\in\mathbb Z\}.
\]

Wu \cite[Thm.~2 and Prop.~11]{wu} showed that stable compression of this
class requires at least $(M-1)/2$ examples if the output must belong
to $\Hc_{M,N}$ and $N\ge2$. Even with arbitrary output, a lower bound
of order $\sqrt M$ holds for sufficiently large $N$. Wu asked whether
$o(M)$ examples suffice uniformly in $N$ when the output is unrestricted
\cite[Sec.~6]{wu}.

We prove that $O(M^{5/7})$ examples suffice. Wu's bounds of
$(M-1)/2$ and $2M-1$ put the proper cost at $\Theta(M)$ for $N\ge2$. The construction in \cite[Appendix~A.3]{wu}
also preserves the retained set if each witnessing pair and each
maximizing example is chosen first in a fixed order.
Thus allowing a predictor outside the class saves a factor of
$\Omega(M^{2/7})$ for every $N\ge2$. Our construction also works
for arbitrary unions of $M$ chains, even when the chains are infinite.

\paragraph{Stability.}
Let $\Hc\subseteq\{0,1\}^{X}$. A sample $S$ is a finite set of labeled
points, realizable if some $h\in\Hc$ fits $S$. On each realizable $S$,
a deterministic encoder $K$ retains a subset $K(S)\subseteq S$. The decoder
$\rho$ receives only this subset and returns a predictor satisfying
$\rho(K(S))(x)=y$ for every $(x,y)\in S$. Reconstruction is
\emph{proper} if the predictor belongs to $\Hc$. Following \cite[Def.~14]{bhmz}, we require
\emph{retained-set stability}, expressed by
\begin{equation}
 K(S)\subseteq U\subseteq S\quad\Longrightarrow\quad K(U)=K(S).
 \label{eq:stable}
\end{equation}

In particular, the predictor is unchanged on \emph{all} of $X$.
On realizable samples this is the prediction-stability condition of
\cite[Def.~8]{hk}, in the set formulation of \cite[Eq.~(1)]{wu}.
A \emph{prediction support}
for a learner at $S$ is any subset of $S$ whose retention guarantees
this equality throughout the deletion interval. Wu \cite{wu} observes
that one can recover the predictor by rerunning the learner on a
support, even if the original scheme uses auxiliary messages.
Our schemes also preserve the subset itself, as in \cite{bhmz,zrl}.
For repeated observations, one can work with the set of distinct
labeled points and keep the first occurrence of each selected point.

\subsection{Main results}
A chain is a family of positive sets totally ordered by inclusion.
Each chain induces a score order on the domain. The score of a point
is the family of sets in the chain containing it, ordered by inclusion.
These families are nested because they are upper sets in a total order.
A chain that realizes the sample therefore ranks every negative
strictly below every positive. For a given threshold representation,
we can use its scores directly.

In each order, sort the examples by increasing score, placing positives
first at ties and resolving remaining ties by a fixed order on $X$.
A \emph{run} is a maximal consecutive block of equal labels.
Let $r(S)$ be the largest number of runs over the $M$ orders, with
a minimum value of one. All orders and tie rules are fixed in advance.
All counts and size parameters are integers.

\begin{theorem}[Adaptive compression]\label{thm:main}
Suppose that the positive sets of a binary class are covered by $M\ge1$
chains under inclusion. There is a single deterministic scheme satisfying
\eqref{eq:stable} without messages such that
\[
 |K(S)|=O\bigl(\min\{M^{5/7},\sqrt{M r(S)}\}\bigr).
\]
The same scheme works for every $r(S)$, without being given a run
bound. Both the domain and the chains may be infinite.
\end{theorem}

How many runs are needed to force a large record? With at most two
runs per order, any negative-positive pair rules out every order that
fails to separate the sample. With three runs, Wu's original examples
already force a square-root lower bound. A fourth run lets us improve
its leading constant.

\begin{theorem}[Lower bound with four runs]\label{thm:four}
Let $k\ge1$. If $M>2k\lceil k/2\rceil+1$, then for all sufficiently
large $N$, every consistent learner for $\Hc_{M,N}$ has a realizable
sample with $r(S)\le4$ and no prediction support of size at most $k$.
\end{theorem}

The construction in Appendix~\ref{app:lower} improves the large-grid
lower bound implied by Wu's criterion $M>2k^2+k$ \cite[Thm.~2]{wu}
from $(1/\sqrt2-o(1))\sqrt M$ to $(1-o(1))\sqrt M$,
even with arbitrary auxiliary messages. Combining the two lower bounds with
Theorem~\ref{thm:main} gives the following dichotomy.

\begin{corollary}[Run threshold]\label{cor:three}
On grids of sufficiently large side length as a function of $M$,
the optimal worst-case stable size on realizable samples with
$r(S)\le r_0$ is $\Theta(1)$ for $r_0=1,2$ and
$\Theta_{r_0}(\sqrt M)$ for every fixed integer $r_0\ge3$.
This holds for both prediction stability and retained-set stability.
\end{corollary}

We prove the corollary in Section~\ref{sec:runs}. Its restriction concerns
the samples on which the guarantee is required. Deleting examples
cannot increase the number of runs, so each such family is closed
under deletion.

\subsection{Proof overview}
\paragraph{From pairs to a majority vote.}
A negative and a positive rule out every order that ranks the negative
at least as high as the positive. Whenever one pair rules out at least
$t$ remaining orders, we retain the pair and discard those orders.
This costs $O(M/t)$ examples. If many orders remain, we work with
$O(t)$ of them. Each pair now conflicts on only a small fraction of
the chosen orders.

Different pairs may conflict on different orders, so none of the
chosen orders need separate the sample. Section~\ref{sec:base} uses
minimax to find a monotone function on each order with small average
squared loss at \emph{every} example. The majority of the median cuts then fits the sample.

\paragraph{Making the vote stable.}
The fractional solution may change when an example is deleted.
Instead of encoding that solution, we fix its cuts one at a time.
For each small subsample, the cuts compatible with its loss budget
form an interval. We take the first cut common to all these intervals.
If the chosen cut has a predecessor, a single subsample rules out
every earlier cut. Retaining it makes
the choice reproducible after deletions. If the first position is feasible,
we need no witness.

The cost of testing only subsamples of size at most $L$ is an increase
of $O(L^{-2/3})$ in the worst-case loss per cut. Section~\ref{sec:frac}
derives this estimate from isotonic regression. With $O(t)$ cuts,
we can afford an increment of order $1/t$ per cut, so tests of size
$O(t^{3/2})$ suffice. Balancing the two terms in $M/t+t^{5/2}$ gives
$t\asymp M^{2/7}$. Appendix~\ref{app:sharp-small-witness} shows that
for the earliest feasible cut with budgets $E_j=1/16+j/(32b)$, a test
cap of order $b^{3/2}$ is necessary to maintain the full-sample loss
invariant uniformly along the selected cuts. How many distinct
examples the witnesses must contain remains open.

\paragraph{Adapting to runs.}
With few runs, we can bypass sequential rounding. Two endpoints per
run fix the score representation, and a small subset of the constraints
fixes a fractional predictor. Section~\ref{sec:runs} shows how to choose
between the two constructions without encoding which one was used.

\paragraph{Beyond chains.}
Section~\ref{sec:boolean} extends the argument to $M$ components, each
a Boolean function of a fixed number of threshold tests. Taking marginal
medians can lose the dependence between tests. We use marginal quantiles
to partition the parameter space and keep a joint distribution on
representatives of the resulting cells. Theorem~\ref{thm:boolean}
allows the threshold parameters to be coupled.

\subsection{Related work}
Benevides et al.~\cite{bcim} and Hanneke and Shaeiri~\cite{hs}
independently proved quadratic lower bounds in VC dimension for stable
compression. Wu \cite{wu} obtained an exponential separation from
ordinary compression using threshold grids. Wu's second question asks
whether VC dimension alone bounds stable compression size across all
finite binary classes. Our bounds depend on the number of chains or
components and do not resolve this second question.

For VC dimension $d\ge1$ and finite Littlestone dimension $\ell$,
Zhou, Rong and Lin \cite[Thm.~1, v2]{zrl} give an upper bound of
$O(d\log^2(2+\ell/d))$. Their bound can be much smaller on short
grids. Binary search on a single coordinate, however, shows that
Littlestone dimension grows without bound with the side length.
The no-clash teaching bound for projected unions of chains \cite{aftd}
distinguishes pairs of concepts on each finite projection. Stability
also requires the learner's choices to agree across deletions.

\section{From pairwise conflicts to fractional predictions}\label{sec:base}

Fix an integer $t\ge1$. Start with all $M$ orders. A negative $x$ and
a positive $y$ \emph{conflict} on order $j$ if $s_j(x)\ge s_j(y)$.
Repeatedly take the first pair conflicting on at least $t$ remaining
orders. Retain both examples and discard every order on which they
conflict. An order realizing the sample always survives. This costs at most $2\lfloor(M-1)/t\rfloor$
examples. Deleting unrecorded points preserves the first eligible pair
at each step and cannot introduce a pair at termination.

Put $b=128t$. If fewer than $b$ orders remain, test them in sequence,
retaining the first conflicting pair for each failed order. On the first
successful order cut strictly above the largest observed negative score,
keeping the first maximizer, and use constant one if there are no
negatives. This takes at most $2b$ further examples. Each retained pair
still rules out its order after deletion, and the retained maximum
still determines the cut. Otherwise, use the first $b$ surviving orders.
The next lemma explains why the pairwise condition on this list is useful.

We first give the argument on a finite domain. A score $s_j$ induces all
cuts on the $j$th order, including both constants. Denote by $\mathcal F_j$
all nondecreasing functions from that score range to $[0,1]$. These are
precisely the mean predictions of mixtures of cuts. For $f=(f_1,\ldots,f_b)$,
use the loss
\[
 \ell_f(x,y)=\frac1b\sum_{j=1}^b(f_j(s_j(x))-y)^2 .
\]
For nonempty closed convex restrictions $\mathcal D_j\subseteq\mathcal F_j$
put $\mathcal D=\prod_j\mathcal D_j$. Write
\[
 V(S,\mathcal D)=\min_{f\in\mathcal D}\max_{z\in S}\ell_f(z)
\]
and use value zero on an empty sample.

Denote the unrestricted product by $\mathcal D_0=\prod_j\mathcal F_j$.

\begin{lemma}\label{lem:pair}
Suppose each negative-positive pair $(x,y)$ in a sample has
$s_j(x)\ge s_j(y)$ on at most $\rho b$ axes. Then the initial
fractional value satisfies $V(S,\mathcal D_0)\le\sqrt{\rho/2}$.
\end{lemma}
\begin{proof}
For any law $P$ on the sample, let $e_j$ be the least error probability
of a cut on axis $j$. Define $B_j$ as the probability that two independent
draws in order give a negative and a positive with $s_j(x)\ge s_j(y)$.
Sort positives by nondecreasing score. For a positive of mass $w$ with
preceding positive mass $u$, cutting at its score makes positive-label
errors of mass at most $u$. It must err on negatives of mass at least
$(e_j-u)_+$, all in conflict with this positive. Thus
\[
 B_j\ge\sum w(e_j-u)_+
 \ge\int_0^{P(Y=1)} (e_j-v)_+\,dv=e_j^2/2 ,
\]
since the constant zero cut gives $e_j\le P(Y=1)$. This reasoning
allows atoms and ties. The mean of $B_j$ over the axes is at most
$\rho P(Y=1)P(Y=0)\le\rho/4$. The mean of $e_j$ is at most
$\sqrt{\rho/2}$ by Cauchy--Schwarz. On binary predictions the squared
loss equals the error indicator, so minimax proves the result.
\end{proof}

\section{Stable rounding by local tests}\label{sec:frac}

A fractional solution with loss below $1/8$ immediately gives a
consistent majority vote. On any example, each incorrect median cut
contributes at least $1/4$ to the sum of squared errors. The difficulty
is that two equally good fractional solutions can give different votes
away from the sample. We need to recover the same cuts from a small
record, even after an arbitrary subset of discarded examples disappears.

\begin{theorem}[Stable rounding]\label{thm:round}
Fix $b$ orders and a number $0\le E<1/8$. On every sample $S$ for which
$\min_f\max_{z\in S}\ell_f(z)\le E$, one can stably retain at most $bL$
examples and reconstruct a consistent majority of $b$ cuts, provided
\begin{equation}\label{eq:Lsize}
 E+2048 b L^{-2/3}<1/8 .
\end{equation}
The integer $L$ and $E$ are fixed across samples. The scheme satisfies
\eqref{eq:stable} without messages.
\end{theorem}

The proof uses the rate for one-dimensional isotonic regression
\cite{isotonic}. Here we need to control the downward bias of the
empirical minimum under arbitrary discrete laws. The bound must hold
after each earlier cut has imposed a convex restriction on its order.
We give the details using the offset Rademacher argument of
\cite{offset}, with explicit constants.

Sampling from a dual law also appears in work on coresets for the
$\ell_1$ one-center problem \cite{carmel}. In our setting, the same
law must work for all orders. The next lemma shows why averaging
the losses over orders costs no additional factor in the test size.

\subsection{A small witness to approximate infeasibility}
\begin{lemma}\label{lem:approx}
For every such product and integer $L\ge1$,
\[
 V(S,\mathcal D)\le
 \max_{U\subseteq S,\ |U|\le L} V(U,\mathcal D)+2048L^{-2/3}.
\]
\end{lemma}
\begin{proof}
Suppose $S$ is nonempty. By minimax \cite{sion}, applied to the simplex
of laws on $S$ and the compact convex set $\mathcal D$, a law $P$ exists
such that
\[
 V(S,\mathcal D)=\min_{f\in\mathcal D} P\ell_f
 =\frac1b\sum_j\min_{h\in\mathcal D_j}P(h(s_j(x))-y)^2.
\]
For an empirical law $P_L$ of $L$ independent samples the analogous
minimum is bounded by $V(\operatorname{supp}P_L,\mathcal D)$. It therefore
suffices to bound, on each single order, the difference of the population
minimum and the expected empirical minimum.

\paragraph{Using curvature twice.}
Omit the index and write $\ell_h(z)=(h(s(x))-y)^2$ for the loss on
one order. Let $f$ minimize $P\ell_h$ and $\hat f$ minimize $P_L\ell_h$
over the same closed convex restriction. Write
$\Delta_h=\ell_f-\ell_h$, and interpret $(h-f)^2$ pointwise at the
score. The first-order inequalities for squared loss give
\[
 P\Delta_h\le -P(h-f)^2,\qquad
 P_L\Delta_{\hat f}\ge P_L(\hat f-f)^2 .
\]
For the bias we consequently have
\[
 P\ell_f-\mathbb E P_L\ell_{\hat f}
 =\mathbb E P_L\Delta_{\hat f}
 \le 2\mathbb E\sup_h\left\{(P_L-P)\Delta_h-
                 \tfrac12(P_L+P)(h-f)^2\right\}.
\]
Indeed, at $h=\hat f$, twice the expression in braces minus
$P_L\Delta_{\hat f}$ equals
\[
 (P_L\Delta_{\hat f}-P_Ld)+(-2P\Delta_{\hat f}-Pd),
 \qquad d=(\hat f-f)^2.
\]
Both terms are nonnegative by the preceding inequalities.
Replace $P$ inside the supremum by an independent empirical copy, taking
the expectation outside by Jensen's inequality. Swap the two observations
of each pair independently with probability one half. Splitting the
supremum over the two samples bounds the result by
\begin{equation}\label{eq:offset}
 4\,\mathbb E\sup_h\left\{Z(h)-\tfrac12\|h-f\|_L^2\right\},
 \qquad Z(h)=L^{-1}\sum_{i=1}^L\epsilon_i\Delta_h(z_i),
\end{equation}
where the $\epsilon_i$ are independent uniform signs and $\|\cdot\|_L$
is the empirical root mean square. We may take all nondecreasing
vectors in $[0,1]^L$ ordered by the observed scores, even allowing
arbitrary tie breaking. We fix the observations for the next two steps.

\paragraph{Nets for ordered vectors.}
For every $0<r\le1$, this set has an $r$-net $\mathcal N_r$ in empirical
root mean square with $\ln|\mathcal N_r|\le 40/r$. To see this, extend
a vector to a nondecreasing step function on $[0,1)$ with equal cell
lengths. Put $\delta=r/2$. Starting from this interval, bisect a dyadic
interval $I$ of variation $v_I$ if $|I|v_I>\delta^2$. There are at most
$\min(2^d,2^{-d}\delta^{-2})$ splits at depth $d$, as the variations
on disjoint intervals sum to at most one. Summing on either side of
$2^d=\delta^{-1}$ gives fewer than $4/\delta$ splits. Replacing the
function on each final interval by its infimum incurs squared error
at most $\sum_I |I|v_I^2\le\delta^2$. Rounding these values down to
multiples of $\delta$ contributes at most another $\delta$ in norm.
Average on each original cell to return to vectors, which cannot increase
the error. The ordered full binary tree with $m$ splits has at most $4^m$
shapes. There are at most $2^{m+1+\lfloor1/\delta\rfloor}$ nondecreasing
assignments to its leaves by counting multisets. Summing over
$0\le m\le4/\delta$ proves the stated bound.

\paragraph{A finite-scale estimate.}
The increments $Z(h)-Z(g)$ have mean zero and exponential moments
bounded by $\exp(2\lambda^2\|h-g\|_L^2/L)$ at argument $\lambda$,
by the Lipschitz constant two of squared loss. Let $r=L^{-1/3}$ and
$r_k=2^{-k}r$. For a nearest net point $h_k$ at each scale,
$\|h-f\|_L^2\ge\|h_0-f\|_L^2/2-r^2$. Thus the expected supremum
inside \eqref{eq:offset} is at most
\[
 \frac{r^2}{2}+
 \mathbb E\max_{g\in\mathcal N_r}\{Z(g)-\|g-f\|_L^2/4\}
 +\sum_{k\ge1}\mathbb E\max_{(g,h)\in\mathcal E_k}[Z(h)-Z(g)],
\]
where $\mathcal E_k$ consists of the pairs at successive scales of
distance at most $3r_k$. The telescoping expansion converges uniformly
by Lipschitz continuity. The middle term is at most $8\ln|\mathcal N_r|/L$
by the exponential moment at $\lambda=L/8$ and $Z(f)=0$.
The $k$th term of the series is at most
$6r_k\sqrt{2\ln|\mathcal E_k|/L}\le6\sqrt{120r_k/L}$, using the same
moment bound optimized over $\lambda$.
Since $\sum_{k\ge1}2^{-k/2}=1+\sqrt2$, multiplying by four gives a
bound of at most
$4(1/2+320+6\sqrt{120}(1+\sqrt2))L^{-2/3}<2048L^{-2/3}$.
This proves the lemma.
\end{proof}

\subsection{Choosing stable cuts}
\begin{proof}[Proof of Theorem~\ref{thm:round}]
Write $\mathcal D_0=\prod_j\mathcal F_j$. At stage $i$ only the first $i$
axes have been restricted. The invariant is
\[
 V(S,\mathcal D_i)\le E_i:=E+i\cdot2048 L^{-2/3}.
\]
On the next axis order all cut positions by the threshold $a$, including
the two constant predictions, and put $h_a(s)=\ind[s\ge a]$. Restrict
the next function by
\begin{equation}\label{eq:median}
 f(s)\le1/2\quad(s<a),\qquad f(s)\ge1/2\quad(s\ge a).
\end{equation}
These conditions are closed and convex. They require that $a$ be
\emph{a} median of the cut distribution, allowing either endpoint of
a median interval. Call the new product $\mathcal D_i(a)$.

For each $U\subseteq S$ of size at most $L$, the cuts with
$V(U,\mathcal D_i(a))\le E_i$ form a nonempty interval of positions.
Indeed the feasible functions prior to the extra restriction form a
convex set. Any one of them supplies a cut by crossing $1/2$. If cuts
$a<c$ are possible, take corresponding feasible functions and any cut
$a<d<c$. Their values at $d$ straddle $1/2$, so a convex combination
has value exactly $1/2$ there. By monotonicity this combination satisfies
\eqref{eq:median} at $d$. The extra top position representing constant
zero cannot be strictly between two cuts.

\emph{Choosing a cut.}
The invariant on $S$ gives a feasible function whose cut belongs to
every interval. Let $a$ be the smallest point of their intersection
and set $\mathcal D_{i+1}=\mathcal D_i(a)$. Every local value is then
at most $E_i$. Lemma~\ref{lem:approx} bounds the full value by
$E_i+2048L^{-2/3}=E_{i+1}$.

\emph{Certifying the choice.}
If $a$ is the first position, record nothing. Otherwise some interval
excludes its predecessor. Since this interval contains $a$, it excludes
every earlier position as well. Record the first subset with this
property in a fixed order on finite subsets. For example, put the
subset containing the largest point of the symmetric difference later.

\emph{Decoding.}
Send the union of the recorded subsets. Consider any deletion that
preserves this union. If the previous cuts are unchanged, each surviving
subset gives exactly the same interval as before. In particular, $a$
remains feasible. Whenever $a$ had a predecessor, the recorded subset
still excludes it, and no earlier witness can appear. Induction therefore
recovers all cuts and all recorded subsets. Taking the retained union
itself as input gives the decoder.

Finally, a single fractional solution satisfies all the median
restrictions on $S$. Each wrong cut costs at least $1/4$ on its axis.
Since $E_b<1/8$, fewer than half the cuts err on any example. We predict
by majority, breaking ties by a fixed rule.
\end{proof}

\begin{theorem}[Power bound for unions of chains]\label{thm:power}
For every integer $t\ge1$ let $b=128t$ and $L=\lceil(65536b)^{3/2}\rceil$.
A union of $M$ chains has a deterministic message-free scheme satisfying
\eqref{eq:stable} with worst-case retention at most
\[
 2\floor{(M-1)/t}+bL .
\]
In particular the size is $O(M^{5/7})$, uniformly in chain length.
\end{theorem}
\begin{proof}
Use the pruning and short-list branch of Section~\ref{sec:base} with
this new $b$ and the same threshold $t$. The short-list branch costs
at most $2b-3$ additional examples. Otherwise each pair conflicts on
fewer than $t$ of the first $b$ remaining axes. Apply Lemma~\ref{lem:pair}
with $\rho=1/128$ and Theorem~\ref{thm:round} with $E=1/16$,
so $E_b\le3/32$. The recorded union preserves pruning, the branch
and all witnesses. The extension below handles arbitrary orders.
Choosing $t=\lceil M^{2/7}\rceil$ proves the rate.
\end{proof}

For the same $L$, we may use the rational increment $1/(32b)$
in place of $2048L^{-2/3}$. The guarantees are unchanged, although
the two budgets can lead to different choices. On a finite grid each
test is a real algebraic feasibility problem. The cost comes from
the number of subsets tested.

\paragraph{Implementation on arbitrary orders.}
The power construction also has a direct description using only order
comparisons. Use as score the family of chain sets containing the
point, ordered by inclusion. These scores are comparable since any two
upper sets in a total order are nested. For the cut with positive
side strictly above $c$, take $c$ to be a score or a formal minimum
$\bot$ predicting one everywhere. On a finite score range, this
names each cut position by the last excluded score or $\bot$.
The constraints now read $f(s)\le1/2$ for $s\le c$ and $f(s)\ge1/2$
for $s>c$. Given values at observed scores satisfying monotonicity and
these bounds, use the extension
\[
 f(s)=\max\big(\{0,\tfrac12\ind[s>c]\}\cup
                      \{f(v):v\le s,\ v\text{ observed}\}\big).
\]
Omit the median term on an unrestricted axis. This extension preserves
all observed values. Thus each test on $U$ can use just its own scores
and previously fixed cuts. All finite-domain arguments about $V$ apply
on the score ranges of $S$.

On the new axis map each position $c$ to the number of distinct
scores of $U$ at most $c$. This nondecreasing map attains every cut
pattern on $U$. By the extension above, the permissible positions are
the inverse image of an interval of patterns. Their minimum $c_U$ is
therefore $\bot$ or an observed score in $U$. Feasibility on $S$
gives a common position, so the minimum of the intersection is
$\max_U c_U$. Retain the first subset attaining this maximum, keeping
nothing when it is $\bot$.

This formulation also works on dense orders, where a cut need not have
a predecessor. Once the earlier cuts are fixed, each surviving $U$
has the same $c_U$ as before. Retaining the first maximizer therefore
fixes both the maximum and the subset chosen to certify it.

For fixed $M,t$ the local order types are finite and can be precomputed
using the rational budgets. With constant-cost comparisons the scan
takes $O_{M,t}(1+n^2+n^L)$ time on $n$ examples. This is an existence
and computability bound with a large exponent.

\section{Adapting to the number of runs}\label{sec:runs}

A long order can have very few label changes. We exploit this by
assigning one variable to each run. Two kinds of examples then suffice
to recover the predictor. The endpoints specify the runs, and a convex
optimality certificate specifies their fitted values.

\begin{lemma}[Fixing a fractional predictor]\label{lem:helly}
Let a fixed compact convex parameter set in $\R^p$ be subject to one
closed convex constraint per example. If feasible, the minimum norm
solution and a certificate for it can be fixed stably by at most $p$
examples.
\end{lemma}
\begin{proof}
If the minimum norm is zero take the empty certificate. Otherwise
intersect the constraints, each restricted to the parameter set, with
the open ball of radius equal to the minimum norm. The intersection
is empty. By Helly's theorem at most $p+1$ sets already have empty
intersection, necessarily including the ball. The original minimizer
remains feasible and is unique by strict convexity of squared norm.
Choose the first subset of at most $p$ examples giving this solution.
It survives every permitted deletion, as does the solution, and no
earlier certificate can appear.
\end{proof}

\begin{lemma}[Run certificate]\label{lem:runs}
On the $b$ surviving orders let $R$ be the sum of their run counts.
If each negative-positive pair conflicts on at most $b/128$ orders,
the sample can be compressed stably to at most $3R$ points.
\end{lemma}
\begin{proof}

For the empty sample use a fixed constant. Otherwise retain the first
and last examples of each run. In each order, replace the training
score of an example by its run index. This preserves every conflict
between a negative and a positive, including ties, because positives
come first at equal scores.

Use one variable per run, bounded in $[0,1]$ and nondecreasing within
each order. Require average squared loss at most $1/16$ on every
example, evaluated at its training indices. Lemma~\ref{lem:pair} gives
feasibility. Lemma~\ref{lem:helly} fixes the minimum norm solution
with at most $R$ additional examples.

A query comes without a label, so we must specify which run to use at
a shared score. In each order take the first run whose final score is
at least the query score, or the last run if there is none. This rule
recovers the training index except for a negative at a score shared
with a positive. In that case it selects the preceding positive run.
Its fitted value is no larger, so the squared error on the negative
can only decrease. Threshold the average prediction at $1/2$.
By Jensen's inequality a mistake would cost at least $1/4$.

The retained endpoints keep every run nonempty and fix its boundaries.
Thus the surviving examples have the same training indices and the
same constraints. The certificate fixes the fitted values, and the
query rule is unchanged everywhere.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The choice of $t$ must itself survive deletion. In particular, choosing
$t$ directly from $r(S)$ would require us to certify a statistic that
can decrease when examples disappear. We instead try a sequence of
scales and certify each failed trial.

Try $t$ in descending powers of two starting with the largest power
at most $\sqrt M$, while $t\ge M^{2/7}$. Restart pruning from the
original sample at each trial, retaining all its records. A short list
ends the procedure. Otherwise stop with Lemma~\ref{lem:runs} if
$R\le128M/t$. If this test fails, record the first collection of
alternating subsequences on the $b$ orders with total length
$\lfloor128M/t\rfloor+1$, allowing empty subsequences. Such a collection
exists since the longest alternating subsequence has length equal to
the number of runs. The recorded subsequences survive deletion, so the test still
fails. No earlier collection can appear. A successful test also remains
successful, since deletion cannot increase the number of runs. If the trials run out, use Theorem~\ref{thm:power} with
$t=\lceil M^{2/7}\rceil$.

Each trial costs $O(M/t)$, including the short list since $t^2\le M$.
These upper bounds grow geometrically. Since $R\le128t r(S)$, the trial must
succeed once $t\le\sqrt{M/r(S)}$. If the first success occurs at $t$, then
either $t>\sqrt M/2$ on the first trial or the preceding trial failed
at $2t>\sqrt{M/r(S)}$. Either way the sum is $O(\sqrt{Mr(S)})$.
If that scale is skipped by the
cutoff then $\sqrt{M/r(S)}<2M^{2/7}$ and the fallback cost is still
$O(\sqrt{Mr(S)})$. The total is always $O(M^{5/7})$.
All records are combined by set union. Rerunning on this union repeats
each trial, so neither the stopping scale nor the individual certificates
need be transmitted.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:three}]
On the empty sample use a fixed constant. On a nonempty sample with
only one label, retain the first example and predict its label everywhere.
If both labels occur and every order has at most two runs, each
nonseparating order ranks all positives before all negatives in the
sorted list. On the first separating order, retain a negative of largest
score and the first positive, using the fixed tie rules. This pair rules
out every earlier order and fixes the cut strictly above the retained
negative. Zero retention cannot distinguish the two constant concepts.

For three runs we use Wu's construction \cite[Thm.~2, Eqs.~(11)--(12)
and Lemma~5]{wu}. On each coordinate the inactive endpoints tie at the
bottom, with positives first. The active negatives follow, then the
active positives. The two consecutive negative blocks merge, leaving
at most three runs. The order reduction preserves this property.
Wu's argument for $M>2k^2+k$ uses small supports only at the designated
samples $S_i$ and the corresponding prediction equalities throughout
their deletion intervals. Appendix~\ref{sec:original} gives the argument.
The upper bound follows from Theorem~\ref{thm:main}.
\end{proof}

\section{Unions of Boolean threshold models}\label{sec:boolean}
Consider fixed score maps $s_{ji}$ to totally ordered sets, Boolean
functions $g_j$ of $d$ bits, and nonempty sets $A_j$ of allowed
tuples of cuts. The cuts may be coupled. Write
\[
 \Hc_j=\{x\mapsto g_j(a_1(s_{j1}(x)),\ldots,a_d(s_{jd}(x))):
                       (a_1,\ldots,a_d)\in A_j\}.
\]
A cut is the indicator of a final segment. Intervals use two tests,
axis-aligned boxes in $p$ dimensions use $2p$, and a fixed decision
tree with $d$ internal nodes uses at most $d$ tests.

\begin{theorem}[Boolean threshold models]\label{thm:boolean}
For each fixed $d\ge1$ there is an integer $r_d$ such that the union
of $M$ such components admits message-free retained-set stable compression of size
\[
 O_d\bigl(M^{5/7}\log^{(4d+2)/7}(2M)\bigr).
\]
The same scheme works simultaneously on every finite sample for which there is a
single $j$ such that every subset of at most $r_d$ examples is
realizable in $\Hc_j$. The realizing tuple may vary with the subset. The sample
itself need not be realizable in the union.
\end{theorem}

To see why a joint law is necessary, consider two tests and their
exclusive OR. At a fixed query, a uniform mixture of the bit pairs
$(0,0)$ and $(1,1)$ has the same marginals as a uniform mixture of
$(0,1)$ and $(1,0)$. Yet the two mixtures give opposite predictions.
We use marginal quantiles only to locate cells in parameter space.
The weights on these cells preserve the dependence between the tests.

First suppose the domain is finite. Identify each cut with its first
accepted score or a formal top position and keep the distinct allowed
tuples on the domain. The fractional prediction $f_j$ is the mean of
the binary predictions under a joint law $\mu_j$ on these tuples.
We use the same average squared loss as in Section~\ref{sec:base}.

\begin{lemma}\label{lem:joint}
Under arbitrary nonempty closed convex restrictions on each law,
the error term in Lemma~\ref{lem:approx} can be replaced for these
models by $C_d(\log^{2d+1}(2L)/L)^{2/3}$.
\end{lemma}
\begin{proof}
On $L$ observations, project each parameter onto the at most $L+1$
distinct cut patterns of its score. Pad these ordered sets to powers
of two. A query accepts a disjoint union of at most $2^d$ boxes in
parameter space, one per accepted bit pattern. A prefix or suffix is
a disjoint union of at most $O(\log(2L))$ dyadic intervals, by following
its boundary in the binary partition tree. Thus each accepted region
is a disjoint union of at most $H=C_d'\log^d(2L)$ dyadic boxes.
Each parameter point belongs to at most $H$ boxes over all scales,
increasing $C_d'$ if needed. Consequently their masses sum to at most
$H$. Round each mass down to a multiple of $u/H$ for $0<u\le1$.
Every query changes by at most $u$. The vector of integers so obtained
has sum at most $H^2/u$ and at most $(4(L+1))^d$ locations. Listing
one location per unit gives a log covering bound
$O_d(\log^{2d+1}(2L)/u)$ in empirical supremum norm. Clip approximants
to $[0,1]$. Net centers need not be feasible predictions: only the
moment bound for increments is used after the curvature step.

The images of the restricted simplices under the prediction maps are
compact convex sets. Thus the minimax and curvature steps through
\eqref{eq:offset} apply verbatim. With $A=\log^{2d+1}(2L)$ the
finite-scale estimate is now
$O_d(r^2+A/(Lr)+\sqrt{Ar/L})$ by summing the same geometric series.
Take $r=(A/L)^{1/3}$ when this is at most one and otherwise use the
trivial loss bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boolean}]
\emph{Local realizability.}
Put $\epsilon=1/32$. A component induces at most $(m+1)^d$ labelings
on $m$ points. For every law on a finite sample, if the minimum
component error exceeds $\epsilon$, then $r=r_d$ independent draws
are unrealizable in that component with probability at least $1/2$.
Indeed, if the first $r$ draws admit a fit, choose one. With conditional
probability at least $1/2$ it makes at least $\epsilon r/2$ errors on
another $r$ draws, by Chebyshev's inequality for sufficiently large $r$.
Randomly swapping the two entries in each pair of draws preserves their
law. For a fixed error pattern with that many errors, the probability
of moving all errors to the second half is at most $2^{-\epsilon r/2}$.
Thus the fit probability is at most
$2(2r+1)^d2^{-\epsilon r/2}\le1/2$ for $r$ large enough.

Repeatedly select the first subset of at most $r$ examples that rules
out at least $t$ surviving components. Retain the subset and discard
the components it rules out. The component in the hypothesis survives,
so the cost is at most $r(M-1)/t$. As in Section~\ref{sec:base}, each
retained subset forces the same elimination after deletion.
Take the first $b=64t$ survivors if available. For every law on the sample, the
expected number of these components ruled out by $r$ draws is less
than $t$. Hence fewer than $2t$ components have minimum error greater
than $\epsilon$. The average minimum error is at most $1/16$.
If fewer than $64t$ survive, take the first component passing all
$r$-point and smaller tests, retaining the first obstruction for each
earlier one. Use $b=1$ in this case. Its minimum error is at most
$\epsilon$ for every law. Minimax as in Lemma~\ref{lem:pair} now
bounds the fractional value by $1/16$ in both cases.

\emph{Locating marginal quantiles.}
Set $q=16d$. In fixed order impose the $p=k/q$ quantiles,
$1\le k<q$, of each of the $d$ cut parameters in each component.
For position $c$ the two constraints are
\[
 \mu_j\{a_i<c\}\le p,\qquad \mu_j\{a_i\le c\}\ge p .
\]
For any local sample the admissible positions form an interval:
between two feasible positions the two corresponding cumulative
distribution functions bracket $p$ at an intermediate position,
so a convex mixture attains $p$ there. The restrictions are linear.
As in Theorem~\ref{thm:round}, use the earliest common position,
retaining the first subset excluding its predecessor if it exists.
For $J=bd(q-1)$ steps use budget increments $1/(32J)$.
Lemma~\ref{lem:joint} makes this valid with
$L=\lceil C_d'' b^{3/2}\log^{2d+1}(2b)\rceil$ for a sufficiently
large fixed constant. The final value is at most $3/32$.
Deleting unrecorded examples preserves each position and its witness.

\emph{Preserving dependence.}
Partition each parameter order into the distinct selected singletons
and the gaps between or outside them. Each gap has marginal mass at
most $1/q$. Otherwise the cumulative mass across the gap would strictly
straddle a prescribed quantile. For each product cell meeting the
allowed set, choose a representative from that intersection by a rule
fixed independently of the sample.

Move the mass of each cell to its representative. At a given query
each bit can change only in the gap containing its decision boundary.
A union bound over the bits gives a change of at most $d/q$ in the
mean prediction, regardless of their dependence. By the triangle
inequality the root mean squared loss at each example is now at most
$\sqrt{3/32}+1/16<1/2$.

It remains to recover weights from the record. On the product of the
representative weight simplices, impose the square of this bound as a
loss constraint for each example. The preceding construction proves
feasibility. Lemma~\ref{lem:helly} fixes suitable weights with at most
$b(2q+1)^d$ additional examples. The earlier records fix the cells and
their representatives, so the weight certificate survives deletion.
Thresholding the average at $1/2$ fits the sample by Jensen's inequality.

The total cost is $O_d(M/t+t^{5/2}\log^{2d+1}(2t))$.
Take $t=\lceil M^{2/7}/\log^{(4d+2)/7}(2M)\rceil$.

\begin{samepage}
\emph{Infinite domains.} Introduce one finite-valued variable per eligible sample
for its retained subset (of the stated size) and one bit per record and query for the
prediction. Each consistency or stability constraint is closed and
involves finitely many variables. The finite-domain construction on
the locations involved satisfies any finite list of constraints.
Compactness of the product of finite discrete spaces gives a scheme
satisfying them all.\qedhere\par
\end{samepage}
\end{proof}

\section{Discussion}

\paragraph{The exponent for unrestricted samples.}
For the worst-case stable size over all grid side lengths, the exponent
lies between $1/2$ and $5/7$. Does a uniform $O(\sqrt M)$ upper bound
hold? Theorem~\ref{thm:main}
shows that a larger lower bound requires samples with growing run counts.
In particular, the entire family of subsamples of the four-run
construction admits an $O(\sqrt M)$ scheme.

Our upper bound charges each cut for a separate
witness. Theorem~\ref{thm:path} shows that the local tests must be large
to maintain the prescribed loss budget. Yet the steps that exhaust the
budget in that example record no witnesses at all. Can one bound the
size of the union of the witnesses directly?

\paragraph{Other component classes.}
The local realizability argument in Section~\ref{sec:boolean} uses only
a bound on the number of label patterns. The rounding step uses more
structure. Ordered parameter coordinates let us partition the parameter
space so that each query changes little when we move the mass of a cell
to a representative. Which other classes admit such a partition that
can itself be recovered after deletions?

\paragraph{Computational cost.}
For fixed $M$ and unit-cost order comparisons, the adaptive scheme
runs in polynomial time in the sample size. Sorting determines the
runs. In a failed trial we may choose the first alternating subsequences
in lexicographic order. In a successful trial $R\le128M/t$, so there
are only finitely many run patterns to consider in the feasibility
and optimality tests. Enumerating the candidate certificates and the
local tests of Section~\ref{sec:frac} gives a large exponent that
depends on $M$. This limits the practical use of the scheme.
For Boolean models the finite-domain construction assumes access to
the allowed tuples. The compactness argument for infinite domains
does not give an algorithm.

\paragraph{Use of AI.}
The authors used ChatGPT, Kimi, and Step to assist
with exploratory discussions, mathematical reasoning, proof development
and review, literature searches, reference checks, computational checks,
manuscript preparation, and preparation of the submission files.

\appendix
\section{A sharper lower bound for large grids}\label{app:lower}

A learner $A$ assigns a predictor $A_S$ to each sample $S$ and is
consistent if it fits every realizable sample. A \emph{support} at $S$
is a set $R\subseteq S$ such that $A_U=A_S$ on all queries whenever
$R\subseteq U\subseteq S$. Prediction stability alone gives such
supports, including for decoders with arbitrary auxiliary messages.

\begin{theorem}\label{thm:lower}
Let $k\ge1$. If $M>2k\lceil k/2\rceil+1$, then for all sufficiently
large $N$, every consistent learner for $\Hc_{M,N}$ has a realizable
sample with no support of size at most $k$. Consequently, for each
$M\ge2$ and all sufficiently large $N$, every stable scheme has
worst-case retention at least
\[
  \left\lceil\frac{\sqrt{4M-3}-1}{2}\right\rceil .
\]
\end{theorem}

Wu \cite[Thm.~2]{wu} proves impossibility for $M>2k^2+k$ using a finite
Ramsey reduction, overlapping samples and integer shifts. We keep
these three steps but change how a pair of endpoints belongs to the
samples. In Wu's construction a coordinate excludes both endpoints
together. Here it can exclude one label while retaining the other.
As a result, two samples with a common predictor suffice for the
contradiction. This raises the leading coefficient of $\sqrt M$ from
$1/\sqrt 2$ to $1$. We also reduce the uniformity of the Ramsey coloring.
Theorem~\ref{thm:local} characterizes the obstruction when only the
designated samples must have small supports.

\subsection{The order reduction}
Let $D$ be a finite ordered set of $q$ levels. Two configurations of a
sample and one query match if a label-preserving bijection of the
samples, extended to the queries, preserves all comparisons and ties
within each coordinate. Order invariance means that matched
configurations have equal predictions. Put
\[
 h=M(k+1)+k\min\{M,k+1\},\qquad
 C=2^{\sum_{s=0}^{2k}2^s h^{M(s+1)}}.
\]
Let $R_h(a;C)$ denote the least size forcing a monochromatic $a$-set in
every $C$-coloring of the $h$-subsets. Assume $N\ge R_h(Mq+h;C)$.
Color each sorted $h$-subset of grid levels by the table of predictions
on every list of $s\le2k$ labeled points and one query using those ranks.
Collapse repeated examples to sets and fill undefined entries arbitrarily.
The table uses at most $\log_2 C$ bits.

On a homogeneous set of $Mq+h$ levels use its first $Mq$ levels in $M$
successive blocks of length $q$, one increasing embedding of $D$ per
coordinate. Pulling back the learner by this one embedding preserves
consistency and support bounds on $D^M$. For any configuration of at most
$2k$ examples and a query, let $m_j$ count its distinct levels on
coordinate $j$. If $\sum_j m_j\le h$, pad their embedded union to $h$
levels from the final unused $h$. The ranks are determined by the within-axis
orders and the fixed block order. The homogeneous tables thus give order
invariance for all such configurations.

\subsection{Splitting the exclusions between endpoints}\label{sec:split}
Let $k,r,M$ be positive integers with $M\ge2r+1$. Define
\[
 H=\lceil k^{k/2}\rceil,\quad T=k(3H+1)+1,\quad
 L\ge MT+4H+10,\quad D=\{-1,0,\ldots,4L+1\},
\]
where $L$ is an integer. Thus $q=4L+3$. Choose disjoint sets
$E_-,E_+\subseteq[M]$ of size at most $r$ each. On their complement
choose positive integer levels $u_j$ of total at most $L$. Form two
examples $(x^0,0)$ and $(x^1,1)$ using
\[
 (x_j^0,x_j^1)=
 \begin{cases}
 (4L+1,4L+1)& j\in E_-,\\
 (-1,-1)& j\in E_+,\\
 (u_j,4L-u_j)& \text{otherwise}.
 \end{cases}
\]
Call the last type of coordinate active. Each labeled endpoint determines
the two extreme sets and all its active levels. Let $S_i$ contain exactly
the examples from the union over all such choices that are classified
correctly by $z\mapsto\ind[z_i>2L]$. A negative endpoint is absent
precisely from the samples indexed by $E_-$, a positive one precisely
from those indexed by $E_+$. In Wu's family a zero level omits both
endpoints from the corresponding sample.

\begin{lemma}\label{lem:local}
Suppose $k\le2r$ and $M>2kr+1$. A learner consistent on $S_1,\ldots,S_M$
and order invariant on the configurations in Appendix~A.1 cannot have
supports of size at most $k$ at all of these samples.
\end{lemma}

\begin{proof}
Suppose such supports $R_i$ exist. Draw $i\to j$ when $R_i\not\subseteq
S_j$. Every outdegree is at most $kr$. Since $Mkr<\binom M2$, some
distinct $a,b$ have neither edge. Then
\[
 A_{S_a}=A_{R_a\cup R_b}=A_{S_b}=A_R,\qquad R=R_a.
\]
For each coordinate $j$, choose $1\le t_j\le T$ with no active level in
$R$ falling in $[t_j,t_j+3H]$. Each of at most $k$ levels excludes at
most $3H+1$ choices. Form the binary matrix $F$ with rows indexed by
$R$, recording a one for each active level above its own band. Call
these levels high. Other active levels are low.

Let $B$ be the columns lying outside the span of the other columns.
They belong to every column basis, so $|B|\le k$. For every $j\notin B$
we can solve
\[
 Fv=0,\quad v\in\mathbb Z^M,\quad v_j>0,\quad
 \|v\|_\infty\le H,\quad |\operatorname{supp}v|\le k+1 .
\]
For a zero column use its unit vector. Otherwise represent column $j$
in at most $k$ independent other columns. Restrict to an invertible
row minor and clear its determinant in Cramer's rule, fixing the sign
to make $v_j$ positive. This gives relations on all rows by uniqueness
in the chosen independent columns. Each determinant has absolute value
at most $s^{s/2}\le H$ for order $s\le k$, by Hadamard's inequality.

\noindent\textbf{Moving a query.}
Fix $j\notin B$ and such a vector $v$. Make copies $R^-$ and $R^+$ by
subtracting or adding $v_\ell$ respectively to the high levels on
coordinate $\ell$. Low levels and extremes remain fixed. Active sums
are unchanged by $Fv=0$ and high levels stay above $t_\ell+2H$.
Membership in $S_a$ is preserved. Thus
\[
 A_{R^-\cup R}=A_R=A_{R\cup R^+}.
\]
On axis $\ell$, add $v_\ell$ to the high negative values and subtract
$v_\ell$ from the high positive values. This takes the first union
bijectively onto the second by sending $R^-$ to $R$ and $R$ to $R^+$.
It preserves all within-axis comparisons. Indeed shifted levels stay
separated from low levels, the active values of the two labels stay on
opposite sides of $(L,3L)$, and the two extremes are fixed. In particular
ties between copies do not cause any ambiguity.

Fix the other coordinates of a query at values in
$\{-1,t_\ell,2L,4L-t_\ell,4L+1\}$. Each such value can stay fixed
during the comparison matching. Start coordinate $j$ at $t_j$ and add
$v_j$ repeatedly until just above $L$. On each step the query entry
moves with the high negatives, staying above the low negatives and below
the high positives since the last value is at most $L+H<3L-H$. Hence
the enlarged samples with the before and after queries match.

Each union has at most $2k$ examples. On every axis outside
$\operatorname{supp}v$ it has at most $k$ distinct values, since the two
copies coincide on that axis. On the other axes there are at most $2k$.
Allowing one additional value per axis for the query gives
$\sum_\ell m_\ell\le M(k+1)+k\min\{M,k+1\}=h$.
The restricted order invariance therefore applies and the displayed
prediction equalities preserve $A_R$ on the query at each step.

The last entry can be changed to $2L$ by order invariance on $R$ since
no active value lies in $(L,3L)$. Starting instead at $4L-t_j$ and
subtracting $v_j$ repeatedly gives the same conclusion, now moving
with the high positives to just below $3L$. Thus switching $t_j$
with $4L-t_j$ does not change the prediction.

Partition $B=E_-\sqcup E_+$ with each part of size at most $r$,
putting $a$ in $E_+$ and $b$ in $E_-$ whenever present. This is possible
since $|B|\le k\le2r$ and $a\ne b$. Use levels $t_j$ on every
active coordinate, of total at most $MT<L$. The negative endpoint
belongs to $S_a$ and the positive one to $S_b$. They agree on $B$ and
differ only by allowed switches elsewhere. The common predictor must
give them the same label, contradicting consistency.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Take $r=\lceil k/2\rceil$ and apply the reduction with $L=MT+4H+10$
and Lemma~\ref{lem:local}. For the consequence use
$2k\lceil k/2\rceil+1\le k^2+k+1$ and maximize the cutoff over the
finitely many smaller $k$. Zero retention fails since the two constants
force different predictions.
\end{proof}

\subsection{Exact limits of the designated samples}\label{sec:limits}

\begin{theorem}\label{thm:local}
Under the parameter conditions in Appendix~\ref{sec:split}, let $k\ge2$.
There exists a deterministic order-invariant learner consistent on
\emph{all} realizable samples, with a support of size at most $k$
at each $S_i$, if and only if
\[
 M\le2kr+1\qquad\text{or}\qquad k\ge2r+1.
\]
Only the designated samples are required to have small supports.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:local} gives necessity. For both constructions call an
axis clean if every negative precedes every positive strictly on that
axis. The default rule takes the first clean axis and cuts strictly
above its largest negative. Use constant one without negatives, or zero
if there is no clean axis. This rule is consistent on realizable samples.
Write $P=L-(M-2r-1)$. Every active level is at most $P$ because each
row has at least $M-2r$ active entries.

\emph{Case $M\le2kr+1$.}
Orient all pairs of axes with outdegrees at most $kr$ by pointing
forward along a cycle up to distances strictly below $M/2$, breaking
antipodal ties by index. Write $J_i$ for the outgoing neighbors of $i$.
Choose a clean axis $i$ whose outgoing neighbors are all unclean if
one exists. It is unique since one of any two candidates points to
the other. Cut on it as in the default rule and use the default if no
candidate exists.

Partition $J_i$ into $k$ groups of size at most $r$, possibly empty.
Use one witness per group, $k-1$ negatives and one positive. Put
the group into $E_-$ for a negative witness or $E_+$ for a positive
witness. Fill this extreme set to size $r$, then fill the other to
size $r$ disjointly, avoiding $i$ throughout since $M\ge2r+1$.
Use level $P$ on $i$ and one elsewhere on the active axes. These rows
lie in $S_i$. Every outgoing neighbor is already unclean, as its
negative witness attains the upper extreme there or its positive witness
attains the lower extreme. Axis $i$ stays clean throughout $S_i$ and
the largest compatible negative value $P$ is retained. The set of these
witnesses thus fixes the predictor on the whole deletion interval.

\emph{Case $k\ge2r+1$ and $M>2kr+1$.}
Fix $2r+1$ axes $Q$ partitioned into nonempty $Q_0,Q_1$. On $Q_0$ vote
one strictly above the largest negative entry strictly below the largest
positive entry. On $Q_1$ vote one at or above the smallest positive entry
strictly above the smallest negative entry. Use the majority if all
thresholds exist and the majority fits the sample. Otherwise use the
default rule.

For each $i$ choose two disjoint extreme sets of size $r$ outside
$Q\cup\{i\}$, possible since $M\ge4r+2$. For each $j\in Q_b$ take
one witness of label $b$ with level $P$ on $j$ and one on other active
axes. All belong to $S_i$.

On each axis in $Q_0$ the negative entry $P$ is retained below an
active positive from $Q_1$. The only possible larger negative is
the upper extreme, which fails the strict comparison with any positive.
The filtered maximum therefore stays $P$. Dually the filtered minimum
on $Q_1$ stays $4L-P$. A negative can receive an incorrect vote only
on $E_-$, a positive only on $E_+$. At most $r$ votes err on any row,
so the same majority predictor fits every intermediate sample.
All tests in both constructions depend only on the labels and
within-axis comparisons.
\end{proof}

\paragraph{What this rules out.}
Optimizing Lemma~\ref{lem:local} over the allowed width $r$ requires
$r\ge\lceil k/2\rceil$ and gives the threshold of
Theorem~\ref{thm:lower}. The converse in Theorem~\ref{thm:local}
rules out a stronger obstruction from those same local assumptions,
even with full order invariance. A learner in the original compression
problem must have small supports on every realizable sample. Additional
constraints from other samples could strengthen the global lower bound.

\subsection{Comparison with the original sample family}\label{sec:original}
In Wu's family \cite[Eq.~(12)]{wu}, an inactive coordinate has value
$-1$ at both endpoints. Write $r$ for the allowed number of inactive
coordinates and $S_i^{\rm W}$ for the samples containing both endpoints
exactly when $i$ is active. Active levels are positive integers
with sum at most $L$, and the active endpoint values are $u_j$ and
$4L-u_j$ as before.

\paragraph{Three runs.}
For completeness, here is Wu's obstruction in the notation of our
shift argument. Take $r=k\ge1$, $M>2k^2+k$, and the same $L$ and
order reduction as for Lemma~\ref{lem:local}. Suppose the learner is consistent
on the designated samples and order invariant on the configurations
covered by the reduction, and each $S_i^{\rm W}$
has a support $R_i$ of size at most $k$. Group indices by equality
of their full predictors. Each $R_i$ fails containment in at most
$k^2$ samples. Every pair in different groups requires at least one
failed containment, since otherwise the union of the two supports
forces equal predictors. If each group had size at most $k$, at least
$M(M-k)/2>Mk^2$ pairs would be in different groups. Thus more than $k$
indices share a predictor.

Use a support from that group to choose bands and the set $B$ of
essential columns as in Lemma~\ref{lem:local}. The shift argument
applies unchanged: inactive entries stay at $-1$, and the shifts
preserve active sums and membership in the chosen sample.
Make exactly $B$ inactive and use $t_j$ on the other coordinates.
Since $|B|\le k$, some index in the group is active. Its sample
contains both endpoints. The common predictor must separate them,
contrary to invariance under the successive switches off $B$.

\paragraph{Local converse.}
Suppose $M\ge r+1$, $r\ge1$, $L\ge M$
and $k\ge2$. Set $P'=L-M+r+1$.

When $M\le2r(k-1)+1$, use the first construction of
Theorem~\ref{thm:local} with outdegree at most $r(k-1)$.
Retain one negative with $r$ inactive axes away from $i$, level $P'$
at $i$ and one on the other active axes. This is the largest possible
negative value at $i$. Partition the outgoing neighbors into at most
$k-1$ groups of size at most $r$. Retain a positive per group with
exactly that group inactive and all active levels one. Every outgoing
axis is unclean due to the positive value $-1$ there. Once again the
retained points force the same cut on $i$.

When $k\ge r+1$ and $M\ge r+2$, fix $r+1$ axes and take the
disjunction of strict cuts above their respective largest negatives,
using the default when undefined or inconsistent. For each $S_i^{\rm W}$
retain one negative per chosen axis $j$ with level $P'$ there, one on
other active axes and $r$ inactive axes avoiding both $i$ and $j$.
These records fix all the cuts. Every negative lies below or at all
cuts, and every positive has an active chosen coordinate.
Thus all deletion intervals at the designated samples have fixed
predictions.

Together these constructions cover every admissible $r$ when
$M\le2k(k-1)+1$. Use the first when $r\ge k$ or $M=r+1$, and the
second otherwise. In this restricted model Wu's leading coefficient
$2$ in the condition $M>2k^2+k$ is therefore sharp for the original
family. Splitting the exclusions changes that coefficient to $1$.

\paragraph{Proof of Theorem~\ref{thm:four}.}
In each coordinate the lower extreme contributes at most a positive
run followed by a negative run, the active scores contribute negatives
then positives, and the upper extreme again contributes positives
then negatives. Thus the label sequence is a subsequence of four
constant blocks with signs $+,-,+,-$. Restriction to $S_i$ and the
order embeddings preserve this bound. The proof of
Theorem~\ref{thm:lower} uses small supports only at these samples.\hfill$\square$

\section{Sharpness of the uniform small-subset bound}\label{app:sharp-small-witness}

We address two questions about the local tests in Section~\ref{sec:frac}.
First, how much can the worst subsample of size at most $L$ underestimate
the full minimax loss? Second, can a gap of this order matter along the
particular sequence of cuts chosen by the algorithm? The first question
concerns the unrestricted product of monotone functions. The second
requires a construction that forces the algorithm to reach the
problematic restrictions.

Recall the loss $\ell_f$ and value $V(S,\mathcal D)$ of
Section~\ref{sec:base}, with $V(\varnothing,\mathcal D)=0$. Write
$\mathcal D_0=\prod_{j=1}^b\mathcal F_j$ for the full product of
nondecreasing $[0,1]$-valued functions. For an integer $L\ge1$ set
\[
 G_L(S,\mathcal D)=V(S,\mathcal D)-
       \max_{\substack{U\subseteq S\\ |U|\le L}} V(U,\mathcal D).
\]
The scores and the allowed functions are kept fixed on all subsets.

\begin{theorem}\label{thm:sharp-small-witness}
There are absolute constants $c,C'>0$ such that for every sufficiently
large integer $L$ and every integer $b\ge C'L^{2/3}$, some sample $S$
of $O(L)$ points satisfies
\[
                    G_L(S,\mathcal D_0)\ge cL^{-2/3}.
\]
The scores can be integer coordinates on a finite grid, each inducing a
strict total order on $S$. A cut on one coordinate fits the sample,
and each negative-positive pair conflicts on fewer than $b/128$ axes.
\end{theorem}

The construction has $m$ groups. A family of balanced signs detects
sparse weights inside groups. A separate family of orders detects
excessive concentration of mass across groups. The uniform law will
attain the full dual value exactly. The between-group test uses
the Hadamard sparsity argument of approximate Carath\'eodory theory
\cite{mirrokni}. We arrange for both tests to be realizable as loss
improvements of monotone predictors.

\begin{proof}
We give explicit constants $C'=2^{31}$ and $c=2^{-30}$.

\paragraph{Balanced signs.}
Partition $N$ positions into two classes of even sizes $n_1,n_2\ge N/4$.
For $R\ge1024N$ there exist signs $\sigma_1,\ldots,\sigma_R\in\{-1,1\}^N$
such that each row sums to zero on each class and
\begin{equation}\label{eq:medaltsign}
 \frac1R\sum_{j=1}^R|\langle\sigma_j,v\rangle|
 \ge\frac18\|v\|_2
 \qquad (|\operatorname{supp}v|\le N/8).
\end{equation}
To see this, take a uniform perfect matching within each class and put
independent opposite signs with random orientation on the matched pairs.
For a fixed unit vector $v$ with the indicated support, the conditional
second moment of $\langle\sigma,v\rangle$ given the matching is
$Y=\sum_{\{i,k\}\text{ matched}}(v_i-v_k)^2\le2$, and its conditional
fourth moment is at most $3Y^2$ by expansion. Thus the conditional first
absolute moment is at least $\sqrt{Y/3}$ by H\"older's inequality.
Writing $v_A$ for the restriction to a class $A$, we have
\[
 \mathbb EY=\sum_A\frac{|A|}{|A|-1}
 \left(\|v_A\|_2^2-\frac{(\sum_{i\in A}v_i)^2}{|A|}\right)
 \ge\frac12 .
\]
Indeed, each position has a uniform partner among the other positions
of its class and at most half that class belongs to the support.
Consequently $\mathbb E|\langle\sigma,v\rangle|\ge1/(2\sqrt6)$.

For independent rows and independent uniform signs $\epsilon_j$,
symmetrization and contraction give
\begin{align*}
 &\mathbb E\sup_{\|v\|_2\le1}\left(
 \mathbb E_\sigma|\langle\sigma,v\rangle|
 -\frac1R\sum_{j=1}^R|\langle\sigma_j,v\rangle|\right)\\
 &\qquad\le\frac2R\mathbb E\sup_{\|v\|_2\le1}
 \sum_{j=1}^R\epsilon_j|\langle\sigma_j,v\rangle|
 \le\frac2R\mathbb E\left\|\sum_{j=1}^R\epsilon_j\sigma_j\right\|_2
 \le 2\sqrt{N/R}.
\end{align*}
The first bound uses an independent copy and random exchanges of rows.
For the second, averaging over one sign gives half the supremum over
$u,v$ of $a_u+a_v+|x_u|-|x_v|$, with $a$ the other terms and
$x_v=\langle\sigma_j,v\rangle$. Replace the difference by $|x_u-x_v|$
and exchange $u,v$ to remove this absolute value. Iterate over the signs.
Some realization thus has deviation at most $1/16$, which proves
\eqref{eq:medaltsign} by homogeneity.

\paragraph{Scores and baseline predictions.}
Let $m\ge2$ be the least power of two with $m^3\ge L$, for $L\ge2$.
Take
\[
 N=128m^2,\qquad R=2m^2\floor{\frac b{4096m^2}},
 \qquad b/4096\le R\le b/2048,\qquad R\ge1024N .
\]
These bounds follow from $b\ge2^{31}L^{2/3}$ and $m<2L^{1/3}$.
Use $m$ groups of $N$ points each, indexed by $(g,i)$, $1\le g\le m$,
$1\le i\le N$. The fraction of positives in group $g$ is
$p_g=1/4+(2g-1)/(4m)$. Both label counts in each group are even
integers at least $N/4$. Also $p_{m+1-g}=1-p_g$.

In each group separately choose rows $\sigma_j^g$ from
\eqref{eq:medaltsign} with the two classes given by the labels.
For each $1\le j\le R$ and each orientation $\tau=\pm1$, use an axis
with score $(g,\tau\sigma^g_{ji})$ in lexicographic order. Predict
$p_g$ on both bins of group $g$. Each bin has that label mean.

On these $2R$ axes the total baseline loss of a point $z=(g,i)$ is
$a_z=2R(y_z-p_g)^2$. Pair opposite labels across reflected groups
$g,m+1-g$. Both members have the same $a_z$. The integer
$h_z=4(2R-a_z)$ belongs to $[0,8R]$ by the divisibility of $R$ by
$2m^2$. Add $8R$ axes indexed by $h=1,\ldots,8R$. Give both members
score 2 if $h\le h_z$. Otherwise give the negative score 1 and the
positive score 3. Predict $0,1/2,1$ at scores $1,2,3$ respectively.
Again these are the label means on occupied bins. Each point now has
total loss $2R$.

Use a Hadamard matrix $H$ of order $m$ with first row all ones,
obtained from tensor powers of the order-two matrix. For each row
$k=2,\ldots,m$ and orientation $\tau=\pm1$ use score
$\tau(2y_z-1)H_{kg}$ on point $z=(g,i)$. Repeat this family
$\floor{R/(m-1)}$ times, giving $P$ axes where $R\le P\le2R$.
Predict $1/2$ everywhere on them. This is the mean label at each
occupied score because under the uniform law both $y_z-1/2$ and its
product with the score have mean zero.

The remaining axes separate the labels perfectly, with injective
scores, and incur zero loss. There are at most $10R+P\le12R<b/128$
axes that could have conflicts. Every point has average baseline
loss $v_*=(2R+P/4)/b$. Since on each axis the baseline is
nondecreasing and equals every occupied bin mean, it minimizes
the uniform mean loss. Thus $V(S,\mathcal D_0)=v_*$.

\paragraph{All sparse laws.}
Fix any probability weights $w$ on at most $L$ points and let
$\rho_g$ be their mass in group $g$. We will improve their mean
loss by at least $R/(65536bm^2)$.

If $\sum_g\rho_g^2>2/m$, let $A_k=\sum_g H_{kg}\rho_g$ for each
nonconstant row. Select the orientation with $\tau A_k=|A_k|$.
On that axis predict $1/2+|A_k|s/2$ at score $s\in\{-1,1\}$,
leaving the opposite orientation unchanged. This reduces the weighted
loss on the selected axis by $A_k^2/4$. The mean reduction on the
$P$ axes is
\[
 \frac{\sum_{k=2}^m A_k^2}{8(m-1)}
 =\frac{m\sum_g\rho_g^2-1}{8(m-1)}>\frac1{8(m-1)},
\]
which suffices since $P\ge R$.

Otherwise, fewer than $m/16$ groups have support larger than
$16m^2=N/8$ since $L\le m^3$. Their total mass is at most
$\sqrt{(m/16)(2/m)}<1/2$. For each remaining group define
$v_i^g=w_{gi}(y_{gi}-p_g)$. We have
$\|v^g\|_2\ge\rho_g/(16m)$, so \eqref{eq:medaltsign} gives
\[
 \frac1R\sum_{j=1}^R\sum_{g\ \mathrm{remaining}}
 |\langle\sigma_j^g,v^g\rangle|\ge\frac1{256m}.
\]
For each such $g$ and each $j$, choose the orientation $\tau$
making $\tau\langle\sigma_j^g,v^g\rangle\ge0$. On this orientation
predict $p_g+\delta s$ at the score $(g,s)$, with
$\delta=1/(256m)$. Keep all other predictions unchanged.
These choices can be made separately for each group because adjacent
$p_g$ differ by $1/(2m)>2\delta$. For each chosen group and row,
the reduction is $2\delta|\langle\sigma_j^g,v^g\rangle|-\delta^2\rho_g$.
The reduction averaged over all $b$ axes is at least
\[
 \frac Rb\left(\frac{2\delta}{256m}-\delta^2\right)
 =\frac{R}{65536bm^2}.
\]

For each fixed nonempty $U\subseteq S$ with $|U|\le L$, minimax
\cite{sion} on its probability simplex and the compact convex product
$\mathcal D_0$ gives
\[
 V(U,\mathcal D_0)
 =\max_{w\text{ on }U}\min_{f\in\mathcal D_0} w\ell_f
 \le v_*-\frac{R}{65536bm^2}.
\]
The same bound holds for the empty set. Thus the gap is at least
$R/(65536bm^2)\ge2^{-30}L^{-2/3}$.

Finally refine every tied bin by sorting positives before negatives
and breaking remaining ties arbitrarily. Nondecreasing predictions
in such a bin have nonpositive covariance with the nonincreasing labels
under the uniform law. Hence mean squared loss is at least the label
variance, attained by the old bin mean. All our predictors remain
valid by keeping them constant on old bins, so the full value and
the gap guarantee are preserved. Giving each point its rank on each
axis realizes these strict orders on the integer grid, with
$|S|=mN<1024L$.
\end{proof}

\begin{corollary}\label{cor:witness-size}
Fix $A>0$. The least integer $L$ guaranteeing
$G_L(S,\mathcal D)\le A/b$ uniformly over finite samples with $b$ orders
and the products of Lemma~\ref{lem:approx} is $\Theta_A(b^{3/2})$
for all sufficiently large $b$. The same order holds when restricted
to $\mathcal D_0$ and the strict, separable samples with fewer than
$b/128$ conflicts per pair in Theorem~\ref{thm:sharp-small-witness}.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:approx} gives the upper bound. For the lower bound,
choose $\eta>0$ so that $C'\eta^{2/3}\le1$ and $c\eta^{-2/3}>A$.
At $L=\floor{\eta b^{3/2}}$ the theorem gives a gap strictly
greater than $A/b$ for every sufficiently large $b$. The gap is
nonincreasing in $L$.
\end{proof}

The preceding bound alone does not say which cuts the algorithm will
choose. To force a particular sequence, we add separating orders on
which the first cut passes every local test. Each such choice costs
the negatives part of their budget. Additional negative examples
then force the positives to pay a comparable cost on other orders.

\begin{theorem}[Sharpness along the selected cuts]\label{thm:path}

Run the local rule with budgets $E_j=1/16+j/(32b)$ and test cap $L$.
For $L\ge2$ and $b\ge2^{42}L^{2/3}$, there is a sample on strict
orders, separable on one order and with fewer than $b/128$ conflicts
per opposite-label pair, for which the rule violates
$V(S,\mathcal D_j)\le E_j$ at some step. Thus the cap required to
maintain this invariant uniformly is $\Theta(b^{3/2})$.
\end{theorem}
\begin{proof}
Work in units of summed loss, with budget $B_j=bE_j$.
Keep the $10R+P$ nontrivial axes of the preceding construction and
call the original examples the core. Its minimax sum is $D=2R+P/4$,
where $b/2048\le D\le5b/4096$. Every core subset of size at most $L$
has value at most $D-1000$ since $R/(65536m^2)\ge4096$.
Set
\[
 n=\left\lceil (b/16-D)32/7\right\rceil+1,\qquad
 q=64,\qquad w=\left\lceil(\sqrt D+\sqrt{n/256})^2\right\rceil .
\]
Start with $n$ separating axes. Add $q$ blocks of $w$ axes, one new
negative per block. In its own block the new negative lies above all
positives. All other negatives lie below all positives there. On the
core axes the new negatives precede the core. Fill unused axes with
separating orders. All comparisons may be strict. We have
$b/4<n<b/3$ and $w\le2D+n/128+1<b/192$, so the axes fit.
The original pairs conflict only on core axes and the new pairs only
on their own block.

Suppose the first $n$ median cuts are constant one. Each negative
then pays at least $n/4$. If every point paid less than $D+n/4$,
the new negative in each block would have prediction vector of norm
less than $\sqrt D$ there. Each positive is below it, so by the
triangle inequality every positive pays in the blocks at least
\[
 F(D)\ge n/4,\qquad F(a)=q(\sqrt w-\sqrt a)_+^2.
\]
This leaves strictly less than $D$ on the core axes for every core
point, a contradiction. But $D'=B_n-n/4$ satisfies
$D-7/16<D'\le D-7/32$.

It remains to force the path. At step $1\le j\le n$ write $s=n-j$
and $a=D-1+7s/32$. For each local test use the core solution of cost
at most $D-1000$ on its core points and zero on new negatives on core
axes. On the first $j$ axes use $1/2$ for negatives and one for
positives. Fit all other separating axes exactly. Within each block
assign its new negative and every positive the value
$\min(1,\sqrt{a/w})$, and all other negatives zero. Each negative
fits the budget since $B_{j-1}-j/4=D'+7s/32-1/32>a$.
For positives we claim
\[
 F(D-1+7s/32)\le n/4+999-s/32 .
\]
By convexity it suffices to check the endpoints. At $s=n$ the left
side vanishes since $D-1+7n/32>w$. At zero, rounding $w$ up adds
at most $64$ to $F(D)$ since the derivative with respect to $w$ is
at most $q$. Also $w/(D-1)<16$, so $|F'(a)|\le192$ on $[D-1,D]$.
Thus $F(D-1)\le n/4+64+192<n/4+999$. Positive loss is at most
$D-1+n/4-s/32<B_{j-1}$.
The first cut therefore passes every local test at each step. The
initial invariant holds by Lemma~\ref{lem:pair}, and the first failure
occurs no later than step $n$. The construction for $L=2$ also
covers singleton tests since the first position remains feasible
on each singleton throughout this prefix. Sufficiency of a cap of the stated
order follows from Lemma~\ref{lem:approx}.
\end{proof}

For $b=128t$ these samples survive pruning unchanged. The initial cuts
in this proof record no witnesses at all. Thus the lower bound concerns
the test size needed to maintain the loss invariant. It gives no lower
bound on the number of retained examples and does not imply that the
final vote misclassifies an example.

\end{document}